\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype,xcolor,balance,needspace}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdftitle={Square-root and linear circuit bounds for noisy translation},pdfauthor={Mark Gladden},pdfsubject={Finite pure-state witnesses and necessary circuit depth for noisy translation}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\spec}{spec}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\sgn}{sgn}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\I}{\mathbf 1}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\ket}[1]{\lvert#1\rangle}

\newcommand{\algebra}{\mathcal A}
\newcommand{\A}{\mathcal A}

\newcommand{\dist}{\norm{\Psi-\Phi_{N,p}}_\diamond}
\title{Square-root and linear circuit bounds\\for noisy translation}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{9 November 2026}
\begin{document}
\lefthyphenmin=3\righthyphenmin=3
\twocolumn[{\maketitle
\begin{abstract}
We compare noisy translation of an $N$-qubit ring with one actual local unitary circuit followed by any input-independent correlated Pauli channel. For integer spread budget $v\ge1$, put $k=\lfloor N/(4v)\rfloor$ and $\delta_v=3/[4(v+1)]$. A pure input, product across disjoint patches, gives unhalved diamond distance at least $D_k(p\sqrt{2\delta_v-\delta_v^2})$, where $p$ is target Bloch retention and $D_k$ is an exact classical discrimination value. This forces depth $\Omega(\sqrt N)$ at fixed nonzero retention and fixed global error below two. For the continuous non-Clifford family $U=V_{\rm out}CV_{\rm in}$, with $C$ globally Clifford and both boundary layers onsite, we strengthen the bound to $D_k(2\sqrt2p/3)\ge2[1-e^{-kp^2/9}]$ and obtain depth $\Omega(N)$. The latter input is product across individual qubits, and the bound applies to every local implementation of the endpoint, including implementations containing non-Clifford gates. Both witnesses are independent of the endpoint-noise weights. The proof combines finite boundary-algebra constraints, pure null-response states and cancellation of every nonconstant measured joint moment. The general-unitary square-root-to-linear gap remains open. We also give a coherent-Hamiltonian square-root action consequence. Historical physical mixed-state formalization and newer scoped Lean checks are distinguished from the analytic pure-state theorems. Recovered earlier driven-GKLS results are mapped to their separate assumptions, not promoted to stronger claims.
\end{abstract}
\vspace{0.8em}}]

\section{Introduction}\label{sec:intro}
We ask how much local coherent evolution is needed to approximate a noisy translation when all noise is applied at the endpoint. Each physical cell is a qubit. The target translates the complete ring by one cell and then depolarizes each output independently; a competing implementation consists of one local unitary circuit followed by a possibly correlated Pauli channel. Both act on the same cells, without an auxiliary physical track. This fixed-circuit, endpoint-noise model is the setting of our finite-depth theorems. A coherent-Hamiltonian consequence is derived by circuit approximation, and earlier driven-GKLS claims are discussed separately as historical results.

The obstruction to implementing a full-cell shift by a finite-depth unitary circuit is established by the support-algebra index of Gross, Nesme, Vogts and Werner~\cite[Theorem 9(3--4)]{Gross2012Index}. Ranard, Walter and Witteveen extended this perspective to approximately locality-preserving unitaries and Hamiltonian generation~\cite[Proposition 4.10, Remark 4.11 and Theorem 5.15]{Ranard2022Converse}, and more recently to approximate cellular automata on finite circles~\cite[Theorems 3.1--3.3]{Ranard2026Approximate}. These results concern automorphisms and appropriate local operator norms. Depolarization destroys multiplicativity, so a quantitative noisy-channel comparison needs an additional argument.

Here that argument produces a physical discrimination experiment. For the coherent circuit $U$, a finite cut identifies an onsite Pauli observable whose pullback differs from the translated observable. A pure state on its input patch has zero circuit response and positive target response. Disjoint patches can be prepared simultaneously. Although correlated noise can create long-range output correlations, Pauli diagonality forces \emph{every} nonconstant selected joint moment to vanish. Thus the measured implementation distribution is exactly uniform, not merely unbiased in each marginal. This yields a lower bound uniform over all allowed endpoint Pauli channels for the same $U$.

The ingredients have established antecedents. The cut argument uses the support-algebra dimension comparison of Gross, Nesme, Vogts and Werner~\cite{Gross2012Index}, followed by the commuting Bell-projector union bound used by Khatri et al.\ in quantum compiling~\cite[Proposition 2 and Appendix C]{Khatri2019Compiling}. The patch optimization specializes the classical two-subspace geometry associated with Halmos~\cite{Halmos1969Subspaces}; Simon reviews the invariant-subspace decomposition and its earlier sources~\cite[arXiv pp.\ 2--3]{Simon2017Projections}. Product-distance amplification follows the familiar multiplicativity of fidelity~\cite[Lemma 8]{Kastoryano2012Cutoff}.

The contribution here is to combine these tools into a finite, noise-independent physical witness for the stated comparator class. For two balanced Hermitian involutions, each with equally many $+1$ and $-1$ eigenvalues, we derive the constrained pure-state optimum explicitly. It converts an overlap deficit $\delta$ into a response at least $\sqrt{2\delta-\delta^2}$, whereas a simple mixed preparation gives $\delta$. A cut deficit of order $1/v$ and order $N/v$ disjoint patches then produce an exponent of order $Np^2/v^2$. Establishing the full joint laws, rather than only the marginal biases, is what makes this combination valid under correlated endpoint noise.

Our resource model differs from general nonunitary cellular automata. Nonunitary information currents need not be rigid~\cite{Wagner2024Information}. Stucchi et al.\ explicitly allow constant-depth implementations of shifts through local isometries or unitary dilations with ancillas~\cite[Theorem 1]{Stucchi2026Channels}; their measurement-assisted construction also permits nonlocal classical communication~\cite[Theorem 3]{Stucchi2026Channels}. These extra physical resources remove the obstruction studied here. Shen et al.\ study static dissipative particle transport and simulators with initialized auxiliaries, resets or instruments, and controlled classical propagation~\cite[Theorem 6.1 and Lemma 6.2]{Shen2026Shallow}. Their spatial amplification uses independent transfer events, including rare arrivals over a growing distance. Our target is a one-cell full-ring shift at fixed retention, with a restricted endpoint comparator. Neither bound numerically improves the other.

The main result concerns global one-use distinguishability, not the accuracy of one marginal or an efficient experimental certification protocol. It needs no quantum reference system, but its input may be entangled within each patch and expensive to determine or prepare. The universal depth lower bound is square-root. We also prove a linear bound when the endpoint becomes Clifford after onsite input and output rotations, with a witness product across individual qubits. The elementary serial-SWAP construction matches that restricted scaling; the general-unitary gap remains open. Figure~\ref{fig:mechanism} summarizes the experiment. The proof proceeds from the cut deficit in Section~\ref{sec:cut}, through the patch optimizer in Section~\ref{sec:pure}, to the joint readout laws in Section~\ref{sec:joint}.

\section{Model and finite theorem}\label{sec:model}
Sites are labeled by $\mathbb Z/N\mathbb Z$. The shift convention is
\begin{equation}\label{eq:target}
 S^\dagger A_j S=A_{j+1},\qquad
 \Phi_{N,p}=\mathcal D_p^{\otimes N}\circ\Ad_S,
\end{equation}
where $\Ad_U(\rho)=U\rho U^\dagger$ and
\begin{equation}\label{eq:depol}
 \mathcal D_p(\rho)=p\rho+(1-p)\Tr(\rho)\I/2,
 \qquad 0\le p\le1.
\end{equation}
Thus $p$ denotes Bloch retention, not error probability.

Write $U=U_L\cdots U_1$ for an actual gate circuit. Each layer is a product of gates on disjoint supports, with each support contained in a consecutive arc of diameter at most $r_\ell$. Fix an integer $v\ge1$ satisfying $\sum_\ell r_\ell\le v$. Both the circuit and its inverse then spread an observable by at most $v$ sites. At fixed range $R$ one may take $v=\max\{1,LR\}$. The gate list, rather than only an abstract locality radius, is part of the hypothesis.

The comparator is
\begin{equation}\label{eq:comparator}
 \Psi=\Lambda\circ\Ad_U,\qquad
 \Lambda(\rho)=\sum_w q_w P_w\rho P_w^\dagger,
\end{equation}
where $P_w$ ranges over full-ring Pauli words, $q_w\ge0$ and $\sum_w q_w=1$. There is no independence, locality or positive-rate assumption on $\Lambda$. It can be singular and can have negative Pauli eigenvalues. Allowing a nonlocal $\Lambda$ enlarges the comparator class for the lower bound; it does not give a local implementation of that noise for an upper construction.

The model includes input-independent stochastic Pauli histories interleaved with a fixed Clifford schedule: conjugating each error through the remaining Clifford gates collects it into a Pauli word after the same coherent circuit. No independence among those histories is needed. This elementary reduction fails for a general non-Clifford schedule. Spatially weak marginal responses can still combine into strong global discrimination.

All channel and classical distances are unhalved and have maximum two. Set
\begin{equation}\label{eq:constants}
\begin{gathered}
 k=\left\lfloor\frac{N}{4v}\right\rfloor,\qquad
 \delta_v=\frac{3}{4(v+1)},\\
 b_v=\sqrt{2\delta_v-\delta_v^2},\qquad \beta=p b_v.
\end{gathered}
\end{equation}
For $0\le b\le1$ define
\begin{equation}\label{eq:D}
\begin{aligned}
 D_k(b)&=2^{-k}\sum_{t=0}^k\binom kt
 \left|(1+b)^t(1-b)^{k-t}-1\right|,\\
 a(b)&=\frac{\sqrt{1+b}+\sqrt{1-b}}2.
\end{aligned}
\end{equation}
Equivalently, $D_k(b)$ is the $\ell^1$ distance between uniform signs and independent signs of bias $b$. This definition covers endpoints without ambiguity; in the mass formula use $0^0=1$, and set $D_0=0$.

\Needspace{17\baselineskip}
\begin{theorem}[Finite pure-patch witness]\label{thm:main}
For the model above,
\begin{equation}\label{eq:main}
\begin{aligned}
 \dist&\ge D_k(\beta)\\
 &\ge2[1-a(\beta)^k]\\
 &\ge2[1-\exp(-k\beta^2/8)].
\end{aligned}
\end{equation}
When $N\ge4v$, one pure input and $k$ separate onsite $X$ or $Z$ readouts realize the first lower bound, allowing additional independent classical flips. The input is a tensor product across disjoint patches of at most $2v+1$ cells and pure spectators. It depends on $U$ and the target, but not on the weights $q_w$. When $N<4v$, the stated bound is zero.
\end{theorem}

The same preparation works for every $\Lambda$ in Eq.~\eqref{eq:comparator}, for a fixed $U$. It need not work for a mixture of different circuits. Nor does the theorem assert an efficient preparation procedure. The readout uses one invocation of the $N$-cell channel, not $k$ independent temporal repetitions. An event-probability gap is $D_k/2$; the associated equal-prior success probability is $1/2+D_k/4$.

\begin{corollary}[Necessary depth]\label{cor:depth}
For $N\ge8v$,
\begin{equation}\label{eq:explicit}
 \dist\ge2\left[1-\exp\left(-\frac{39p^2N}{4096v^2}\right)\right].
\end{equation}
At fixed $p>0$ and fixed gate range, any family with global error at most $\varepsilon_0<2$ requires $L=\Omega(\sqrt N)$. If $0<\varepsilon_0<2$, $N\ge8v$ and the error is at most $\varepsilon_0$, then
\begin{equation}\label{eq:inversion}
 v\ge\sqrt{\frac{39p^2N}{4096[-\log(1-\varepsilon_0/2)]}}.
\end{equation}
\end{corollary}

For $N<8v$, one already has $v>N/8$, so this complementary regime does not weaken the asymptotic conclusion. At zero error and $p>0$, the positive finite bound excludes $N\ge4v$ directly; no logarithmic division is needed. If $p=p_N$ varies, $p_N^2N/v_N^2\to\infty$ suffices for distance tending to two. At $p=0$, the theorem is necessarily vacuous: a completely depolarizing endpoint channel realizes the target with no transport.

\begin{figure*}[t]
\centering
\includegraphics[width=0.98\textwidth]{figure1_mechanism.pdf}
\caption{One pure input distinguishes a fixed circuit from noisy translation for every allowed endpoint Pauli channel. (a) Two strips of $v+1$ candidate output cells have starting sites separated by $4v$; one onsite readout is selected in each. Shaded input patches contain at most $2v+1$ cells. Solid arrows identify the shifted target sources, while the outer sloping lines bound the coherent backward support. Patches are disjoint, including at the periodic seam. The schematic uses $v=3$. (b) On each patch, $\langle U^\dagger A_iU\rangle=0$ and $\langle S^\dagger A_iS\rangle=b_i\ge b_v$. All nonempty measured joint moments of the implementation vanish, giving the uniform law for arbitrary Pauli weights $q_w$. The target law is a biased product. Only these measured laws are shown; the implementation output state need not factorize.}\label{fig:mechanism}
\end{figure*}

\section{A finite cut forces a response deficit}\label{sec:cut}
We use normalized trace $\tau(B)=\Tr(B)/\dim\mathcal H$ and normalized Hilbert--Schmidt inner product $\tau(B^\dagger C)$. The following finite statement is the structural input.

\begin{lemma}[Onsite strip deficit]\label{lem:cut}
If $N\ge4v$, every strip $J$ of $v+1$ consecutive output cells contains $A_j\in\{X_j,Z_j\}$ such that
\begin{equation}\label{eq:deficit}
 \begin{gathered}
 P=S^\dagger A_jS,\qquad M=U^\dagger A_jU,\\
 g=\tau(PM),\qquad 1-|g|\ge\delta_v.
 \end{gathered}
\end{equation}
Both $P$ and $M$ are balanced Hermitian involutions on the common input patch $[j-v,j+v]$.
\end{lemma}

\begin{proof}
First work on a sufficiently long finite open chain, with a cut between $-1$ and $0$. Put $F(B)=U^\dagger BU$. Let $\algebra_-$ be the algebra on sites left of the cut, $\algebra_{\rm deep}$ the algebra strictly left of $-v$, and $W=[-v,v)$. Forward and inverse locality give
\begin{equation}\label{eq:inclusions}
 \algebra_{\rm deep}\subset F(\algebra_-)
 \subset\algebra_{\rm deep}\otimes\algebra_W.
\end{equation}
A finite-dimensional subalgebra of $M_a\otimes M_b$ containing $M_a\otimes\I$ is $M_a\otimes\mathcal B$ for a subalgebra $\mathcal B\subset M_b$. Matrix-unit multiplication and extraction prove this directly; details are in Appendix~\ref{app:cut}. Dimension preservation under $F$ therefore yields
\begin{equation}\label{eq:boundaryalgebra}
 F(\algebra_-)=\algebra_{\rm deep}\otimes\mathcal B,
 \qquad \dim_{\C}\mathcal B=4^v.
\end{equation}
The dimension-flow principle is the support-algebra method of Gross, Nesme, Vogts and Werner~\cite[Sections 7.1--7.3]{Gross2012Index}. Here the finite factorization above gives the rank estimate directly; no new channel index is introduced.

Take $J=[-v-1,0)$ and $m=v+1$. Normalized conditional expectation $E_W$ defines the completely positive unital Hilbert--Schmidt contraction $K=E_WF|_{\algebra_J}$, with range in $\mathcal B$. Let $T_s:\algebra_J\to\algebra_{J+1}\subset\algebra_W$ be the shift embedding composed with onsite Pauli conjugations. For each $j\in J$ choose the $X_j,Z_j$ signs $s_{j,\alpha}$ so that $s_{j,\alpha}g_{j,\alpha}=|g_{j,\alpha}|$ (either sign at zero). Such signs are independent and physically implemented by onsite Pauli conjugations; the $Y$ sign is their product. The map $T_s$ is an isometry. Thus $T_s^\dagger K$ has rank at most $4^v$ and norm at most one, and
\begin{equation}\label{eq:ranktrace}
 \frac{\Re\Tr_{\rm HS}(T_s^\dagger K)}{4^{v+1}}\le\frac14.
\end{equation}
The denominator is the \emph{operator-space} dimension.

Define the reduced Schr\"odinger channel $\mathcal E$ by $\mathcal E^\dagger=T_s^\dagger K$. Here $T_s^\dagger$ is normalized conditional expectation onto the shifted algebra followed by its signed inverse identification. Consequently $\mathcal E^\dagger$ is completely positive and unital, and $\mathcal E$ is trace preserving. For the normalized Choi state $J(\mathcal E)=(\mathcal E\otimes\mathrm{id})(|\Omega\rangle\langle\Omega|)$, each \emph{ordinary} Bell stabilizer $B\otimes B^{\mathrm T}$, $B=X_j,Z_j$, has expectation
\[
 \tau(B\mathcal E^\dagger(B))
 =\tau(T_s(B)F(B))=|g_{j,\alpha}|.
\]
The $2m$ projectors $Q_B=(\I+B\otimes B^{\mathrm T})/2$ commute and their product is $|\Omega\rangle\langle\Omega|$. The channel and adjoint have the same real superoperator trace, so the entanglement fidelity is
\begin{equation}\label{eq:fidelity}
 F_e=4^{-m}\Tr_{\rm HS}(T_s^\dagger K)\le\frac14.
\end{equation}
The commuting-projector union bound gives
\begin{equation}\label{eq:bell}
 F_e\ge1-\frac12\sum_{j\in J,\,\alpha=X,Z}
 (1-|g_{j,\alpha}|).
\end{equation}
Khatri et al.\ use this commuting-projector local/global fidelity mechanism for unitary compiling costs~\cite[Proposition 2 and Appendix C]{Khatri2019Compiling}. The argument above derives the corresponding reduced-channel inequality directly; it does not assume that their proposition is stated for arbitrary channels. Equations~\eqref{eq:fidelity}--\eqref{eq:bell} give a deficit sum at least $3/2$, and one of the $2(v+1)$ terms is at least $\delta_v$.

For the ring, periodically lift the actual ordered gate layers to a long open chain, truncating only at distant boundaries. The causal window of the strip has $3v+1$ cells. Under $N\ge4v$, it contains no repeated ring site, and its normalized Pauli overlaps agree with those for the same whole ring circuit. Appendix~\ref{app:cut} explains the transfer and packing. Finally, $P$ and $M$ are conjugates of traceless Pauli involutions. Their support is in $[j-v,j+v]$, with $j+1$ inside because $v\ge1$. Trace factorization proves balance on that patch.
\end{proof}

The actual circuit hypothesis cannot be replaced by a locality-radius hypothesis. The shift itself has radius one and has all the overlaps in Eq.~\eqref{eq:deficit} equal to one. A gate-list lift is what ties the two locality inclusions to zero net flow through the open-chain cut.

Select strips beginning at $4vi$, for $i=0,\ldots,k-1$. If $j_i\in[4vi,4vi+v]$ is selected by Lemma~\ref{lem:cut}, its patch $[j_i-v,j_i+v]$ lies in $[4vi-v,4vi+2v]$. The selected centers have cyclic gaps at least $3v$, including the last-to-first gap. Their patches are therefore disjoint.

\section{Pure states with zero circuit response}\label{sec:pure}
The next lemma isolates the improvement supplied by pure patches. The two-dimensional decomposition is classical two-projection geometry~\cite{Halmos1969Subspaces,Simon2017Projections}. We give a self-contained constrained optimization, including the endpoint multiplicities; the exact optimization formula is not being attributed to those references.

\Needspace{12\baselineskip}
\begin{lemma}[Balanced null-state optimization]\label{lem:pure}
Let $P$ and $M$ be Hermitian involutions on a finite even-dimensional space, with $\Tr P=\Tr M=0$. Define
\begin{equation}\label{eq:C}
 C=\tfrac12(PM+MP),\qquad
 c_*=\mathop{\rm argmin}_{c\in[\min\spec C,\max\spec C]}|c|.
\end{equation}
Then
\begin{equation}\label{eq:optimum}
\begin{aligned}
 \max_{\norm{\psi}=1,\,\langle M\rangle_\psi=0}\langle P\rangle_\psi
 &=\max_{\rho\ge0,\,\Tr\rho=1,\,\Tr(M\rho)=0}\Tr(P\rho)\\
 &=\sqrt{1-c_*^2}\ge\sqrt{1-\tau(PM)^2}.
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
Let $E=(\I+P)/2$. Diagonalize $EME$ on $\operatorname{ran}E$. An eigenvector $u$ with eigenvalue $c\in(-1,1)$ has the partner $w=(Mu-cu)/\sqrt{1-c^2}$, and on their two-dimensional span
\begin{equation}\label{eq:blocks}
 P=Z,\qquad M=cZ+\sqrt{1-c^2}X.
\end{equation}
The two trace-balance conditions pair the remaining common eigenspaces into blocks with $c=\pm1$. Thus the spectral interval in Eq.~\eqref{eq:C} is the interval of these block parameters, and $g=\tau(PM)$ lies in it. Appendix~\ref{app:geometry} supplies the endpoint multiplicity argument.

If the interval contains zero, a superposition of eigenvectors inside $\operatorname{ran}E$ has zero $M$ expectation and $P$ expectation one. Otherwise choose the block whose parameter $c=c_*$ is closest to zero. Write $s=\sqrt{1-c^2}$. For $|c|<1$ the unit vector
\begin{equation}\label{eq:state}
 \psi=\sqrt{\frac{1+s}{2}}u
 -\sgn(c)\sqrt{\frac{1-s}{2}}w
\end{equation}
has $\langle M\rangle=0$ and $\langle P\rangle=s$. At the remaining endpoints $M=\pm P$, an equal superposition of opposite $P$ eigenvectors gives value zero.

For an upper bound valid for every density matrix,
\begin{equation}\label{eq:dual}
 (P-c_*M)^2=(1+c_*^2)\I-2c_*C
 \le(1-c_*^2)\I.
\end{equation}
For $c_*>0$ use $C\ge c_*\I$, and for $c_*<0$ use $C\le c_*\I$; the zero case is immediate. A state with zero $M$ expectation thus has $\Tr(P\rho)\le\norm{P-c_*M}\le\sqrt{1-c_*^2}$. Finally $|c_*|\le|g|$ proves the last inequality.
\end{proof}

For the pair in Eq.~\eqref{eq:blocks}, $g=c$ and the trace-only estimate is exact. This is local geometric sharpness, not optimality of the global depth exponent. Balance is essential: with $P=\operatorname{diag}(1,-1,-1,-1)$ and $M=\operatorname{diag}(1,1,1,-1)$, one has $g=0$ but the constrained optimum is zero. Such unbalanced pairs do not arise in Lemma~\ref{lem:cut}.

For comparison, writing $d=\dim\mathcal H$, the density matrix
\begin{equation}\label{eq:mixed}
 \rho_{\rm mix}=\frac1d\left(\I+\frac{P-gM}{1+|g|}\right)
\end{equation}
is positive and satisfies $\Tr(M\rho_{\rm mix})=0$ and $\Tr(P\rho_{\rm mix})=1-|g|$. It gives the earlier mixed-patch bound with bias $p\delta_v$. The pure optimizer improves the guaranteed bias to $pb_v$, changing the exponent from order $Np^2/v^3$ to order $Np^2/v^2$ without changing the comparator model.

\section{The complete measured laws}\label{sec:joint}
For each disjoint selected patch, apply Lemma~\ref{lem:pure} to $P_i,M_i$ from Lemma~\ref{lem:cut}. Choose a pure state $\psi_i$ with
\begin{equation}\label{eq:patchmeans}
 \langle M_i\rangle_{\psi_i}=0,\qquad
 b_i:=\langle P_i\rangle_{\psi_i}\ge b_v.
\end{equation}
Tensor these states and arbitrary pure one-cell spectators to obtain a full-ring pure input $\rho$. Measure $A_i$ separately at the selected output sites, with outcomes $x_i\in\{-1,1\}$.

For every nonempty subset $T$ of readouts, $A_T=\prod_{i\in T}A_i$ is a Pauli word, hence an eigenoperator of $\Lambda^\dagger$. Write its eigenvalue as $\lambda_T$, with no factorization assumption. Multiplicativity of the coherent pullback and the disjoint preparation give
\begin{equation}\label{eq:allmoments}
\begin{aligned}
 \E_\Psi\prod_{i\in T}x_i
 &=\Tr\!\left[\rho U^\dagger\Lambda^\dagger(A_T)U\right]\\
 &=\lambda_T\Tr\!\left[\rho\prod_{i\in T}M_i\right]\\
 &=\lambda_T\prod_{i\in T}\langle M_i\rangle_{\psi_i}=0.
\end{aligned}
\end{equation}
Boolean Fourier inversion now identifies the whole distribution as $u_k(x)=2^{-k}$. Equivalently, before the noise the selected outcomes are uniform, and each Pauli word merely flips a subset of those signs. Any mixture of such flips leaves the uniform law unchanged. Neither the noise channel nor the physical output state is asserted to factorize. Checking only single-readout means would not justify this conclusion.

For the target, $\Phi_{N,p}^\dagger(A_T)=p^{|T|}\prod_{i\in T}P_i$. All its moments factorize, so its measured law is
\begin{equation}\label{eq:productlaw}
 q(x)=2^{-k}\prod_{i=1}^k(1+p b_i x_i).
\end{equation}
Independent classical flips with mean $b_v/b_i$ reduce each bias to $\beta=pb_v$, leaving $u_k$ unchanged. The resulting $\ell^1$ distance is Eq.~\eqref{eq:D}. Measurement and classical processing cannot increase trace distance, and the diamond norm dominates output distance for this no-reference input. This proves the first inequality of Theorem~\ref{thm:main}.

For any probability laws $q,r$,
\begin{equation}\label{eq:affinity}
\begin{aligned}
 \norm{q-r}_1&=2\left(1-\sum_x\min(q_x,r_x)\right)\\
 &\ge2\left(1-\sum_x\sqrt{q_xr_x}\right).
\end{aligned}
\end{equation}
Affinity multiplies for products, giving $a(\beta)^k$. Moreover
\begin{equation}\label{eq:abase}
 a(b)^2=\frac{1+\sqrt{1-b^2}}2
 \le1-\frac{b^2}{4}\le e^{-b^2/4}.
\end{equation}
This proves Eq.~\eqref{eq:main}. It is the standard fidelity/product-distance amplification also used in Ref.~\cite[Lemma 8, Eq.\ (11)]{Kastoryano2012Cutoff}, with the unhalved convention made explicit.

Finally,
\begin{equation}\label{eq:constant}
 v b_v^2=\frac{3v(8v+5)}{16(v+1)^2}\ge\frac{39}{64}
 \quad(v\ge1).
\end{equation}
The expression is increasing, since its derivative is $3(11v+5)/[16(v+1)^3]$, and equality holds at $v=1$. For $N\ge8v$, $k\ge N/(8v)$, which gives Corollary~\ref{cor:depth}. Figure~\ref{fig:bounds} compares the exact classical lower bounds supplied by the pure and mixed preparations.

\begin{figure*}[t]
\centering
\includegraphics[width=0.98\textwidth]{figure2_bounds.pdf}
\caption{Guaranteed witness lower bounds at $N=2^{20}$, as functions of the circuit-spread budget $v$; $k=\lfloor N/(4v)\rfloor$. Solid curves use the pure bias $p\sqrt{2\delta_v-\delta_v^2}$ and dashed curves the mixed bias $p\delta_v$, at the two indicated Bloch retentions. The dotted pure-state curve is the universal exponential lower bound in Eq.~\eqref{eq:main}. All values are scalar evaluations of classical probability formulas, not simulations of a million-qubit state and not exact diamond distances. The supplied script evaluates binomial tails stably and checks small cases by direct summation.}\label{fig:bounds}
\end{figure*}

\section{Spectral and Clifford consequences}\label{sec:refinements}
The trace bound can discard useful patch information. Keeping each exact optimum $b_i=\sqrt{1-c_{*,i}^2}$ gives
\begin{equation}\label{eq:spectral}
 \dist\ge2\left[1-\exp\left(-\frac{p^2}{8}\sum_i b_i^2\right)\right].
\end{equation}
If every selected compression spectrum straddles zero, then all $b_i=1$ and $D_k(p)$ applies. This is a verifiable sufficient spectral condition. It is not asserted for every shallow circuit, and finite random examples do not establish a generic or universal linear bound.

\begin{corollary}[Clifford circuits]\label{cor:clifford}
If $U$ is Clifford as well as an actual local circuit, then
\begin{equation}\label{eq:clifford}
 \dist\ge D_k(p)\ge2[1-\exp(-kp^2/8)].
\end{equation}
At fixed $p>0$, fixed range and error below two, the necessary depth is $\Omega(N)$.
\end{corollary}
\begin{proof}
Each $M_i$ is a signed Pauli word, so its overlap with $P_i$ is in $\{-1,0,1\}$. The positive deficit in Lemma~\ref{lem:cut} excludes $\pm1$. Thus $g_i=0$, and Lemma~\ref{lem:pure} gives $b_i=1$. The proof in Section~\ref{sec:joint} applies unchanged. If $N\ge8v$, then $k\ge N/(8v)$ and fixed nonmaximal error forces $v=\Omega(N)$. Otherwise $v>N/8$ already does so.
\end{proof}

A nearest-neighbor serial-SWAP circuit implements the cyclic shift in $N-1$ gates and depth $O(N)$. Following it by the target independent depolarizing channel gives an allowed implementation. This matches the linear scale in the Clifford class. For arbitrary unitaries it leaves a square-root-to-linear gap; the local sharpness in Lemma~\ref{lem:pure} does not close it.

\section{Linear bounds for locally dressed Cliffords}\label{sec:dressed}
Assume, in addition to the model of Section~\ref{sec:model}, that
\begin{equation}\label{dress:eq:dressing}
 U=V_{\rm out} C V_{\rm in},
\end{equation}
where $C$ is globally Clifford and $V_{\rm in},V_{\rm out}$ are products of single-qubit unitaries. The actual implementation of $U$ need not use Clifford gates. Indeed,
\begin{equation}\label{dress:eq:resource}
 C=V_{\rm out}^\dagger U V_{\rm in}^\dagger
\end{equation}
has a local gate implementation with the same spread budget, because the two extra onsite layers have diameter zero. The resource bound therefore constrains every implementation of this endpoint class.

Such boundary-dressed architectures are established: conjugated Clifford circuits use common single-qubit basis changes~\cite[Definition 2.1]{Bouland2018Conjugated}; noisy-Clifford simulation allows product inputs and single-qubit measurements~\cite[Section 4.1]{Nelson2026Noisy}; magic-augmented Clifford circuits include non-Clifford boundary layers~\cite{Zhang2026Designs}. We claim no new architecture. Our claim is a worst-case transport discrimination theorem with arbitrary correlated endpoint Pauli noise. It is not obtained by conjugating the noise into the Clifford frame, because a non-Clifford output rotation generally destroys Pauli diagonality.

\begin{theorem}[Single-qubit product witness]\label{dress:thm:main}
Under Eq.~\eqref{dress:eq:dressing}, let $b=2\sqrt2/3$ and $k=\lfloor N/(4v)\rfloor$. Then
\begin{equation}\label{dress:eq:main}
 \dist\ge D_k(pb)\ge2[1-\exp(-kp^2/9)].
\end{equation}
For $N\ge4v$, one pure input, product across individual qubits, and $k$ separate physical $X$, $Y$ or $Z$ readouts realize the first bound after independent classical flips. The input and raw readouts depend on $U$ and the shift, but not on $p$ or the noise weights. For $N\ge8v$,
\begin{equation}\label{dress:eq:linear}
 \dist\ge2[1-\exp(-Np^2/(72v))].
\end{equation}
Thus fixed $p>0$, fixed range and fixed global error below two require depth $\Omega(N)$.
\end{theorem}

For error $0<\varepsilon<2$ and $N\ge8v$, the finite inversion is $v\ge Np^2/[72\log(1/(1-\varepsilon/2))]$. Otherwise $v>N/8$ already gives the linear scale. At zero error and $p>0$, the positive bound excludes $N\ge4v$ directly. At $p=0$ the bound is vacuous. Single-qubit states need not be Pauli eigenstates; finite-precision preparation complexity is not claimed.

\subsection{A defective whole onsite algebra}
Every strip of $v+1$ output sites contains $j$ with
\begin{equation}\label{dress:eq:defect}
 C^\dagger\A_j C\ne\A_{j+1}.
\end{equation}
To see this, use the finite-open factorization in Eq.~\eqref{eq:boundaryalgebra} for the actual implementation in Eq.~\eqref{dress:eq:resource}. The boundary algebra has dimension $4^v$. If every site of $J=[-v-1,0)$ transported its entire onsite algebra correctly, multiplicativity would place $\A_{J+1}$, of dimension $4^{v+1}$, inside that boundary algebra. This is impossible. The ordered periodic lift used in Lemma~\ref{lem:cut} transfers this conclusion to each ring strip when $N\ge4v$. The lift need not be globally Clifford; locality proves the dimension statement, and selected pullbacks inherit the actual ring endpoint's Pauli property. An abstract radius-one shift still does not satisfy the actual-gate hypothesis.

\subsection{The dressed overlap budget}\label{dress:sec:overlap}
Fix a defective site $j$ and put $t=j+1$. The three operators
\begin{equation}
 Q_a=C^\dagger\sigma_j^a C,\qquad a\in\{X,Y,Z\},
\end{equation}
are signed, nonidentity Pauli words with the Pauli multiplication relations. If two are supported only on $t$, their product is too. Hence the number supported only on $t$ is zero, one or three. Three would imply $C^\dagger\A_j C=\A_t$, so at a defective site it is at most one.

Work in the $V_{\rm in}$ frame. If $\rho'$ is prepared in this frame, its physical input is $V_{\rm in}^\dagger\rho' V_{\rm in}$, which preserves product character. For physical output axis $i$, write
\begin{equation}\label{dress:eq:rotations}
\begin{aligned}
 V_{\rm out}^\dagger\sigma_j^i V_{\rm out}
 &=\sum_a A_{ia}\sigma_j^a,\\
 V_{\rm in}\sigma_t^i V_{\rm in}^\dagger
 &=\sum_b B_{ib}\sigma_t^b,
\end{aligned}
\end{equation}
where $A,B\in SO(3)$ use the local rotations at $j$ and $t$, respectively. Define
\begin{equation}\label{dress:eq:PM}
 M_i=\sum_a A_{ia}Q_a,\qquad
 P_i=\sum_b B_{ib}\sigma_t^b,\qquad
 g_i=\tau(P_iM_i),
\end{equation}
with normalized trace $\tau$ on a common patch.

If no $Q_a$ is onsite at $t$, Pauli orthogonality gives $g_i=0$ for every $i$. If exactly $Q_{a_0}=s\sigma_t^{b_0}$ is onsite, with $s=\pm1$, then
\begin{equation}\label{dress:eq:budget}
 g_i=s A_{ia_0}B_{ib_0},\qquad
 \sum_{i=X,Y,Z}|g_i|\le1.
\end{equation}
The inequality is Cauchy--Schwarz for two unit columns, or follows by summing $2|xy|\le x^2+y^2$. Consequently one physical Pauli axis satisfies
\begin{equation}\label{dress:eq:third}
 |g_i|\le\frac13.
\end{equation}
This scalar ingredient is not new: the same coordinate-product $1/3$ minimax bound appears for Clifford dual-unitary edge probes in Pahari~\cite[Theorem 10.2]{Pahari2026Masking}. That setting permits tetrahedral preparation/readout. Here a forced onsite-algebra defect supplies the rank-one form, and the readout must remain a physical Pauli: an arbitrary rotated readout need not be an eigenoperator of the endpoint noise.

\subsection{A constructive product-state witness}\label{dress:sec:product}
The next argument turns Eq.~\eqref{dress:eq:third} into a pure product preparation with
\begin{equation}\label{dress:eq:means}
 \langle M_i\rangle=0,\qquad
 \langle P_i\rangle\ge\sqrt{1-g_i^2}\ge\frac{2\sqrt2}{3}.
\end{equation}
No general balanced-operator decomposition is required for this construction.

\paragraph{No onsite Pauli direction.}
Fix qubit $t$ in the $+1$ eigenstate of $P_i$ and put all other patch qubits in the maximally mixed state. Every $Q_a$ has a nonidentity factor outside $t$, so $\langle M_i\rangle=0$.

Purify the other qubits one at a time while holding the target qubit fixed. With previous choices fixed and later spectators still mixed, the expectation is an affine function $c+h\cdot r$ of the next qubit's Bloch vector $r$. At $r=0$ the current expectation is zero, so $c=0$. Choose a unit vector perpendicular to $h$; if $h=0$, any unit vector works. This preserves zero expectation and makes that qubit pure. Finite induction yields a pure tensor product with target response exactly one. Only one scalar constraint is preserved on this patch.

\paragraph{One onsite Pauli direction.}
Relabel the encoded axes and choose a local basis at $t$ so that, up to signs absorbed into coefficients,
\begin{equation}\label{dress:eq:rankone}
 Q_3=Z_t,\qquad Q_1=X_t\otimes W,\qquad
 Q_2=Y_t\otimes W,
\end{equation}
where $W$ is a nonidentity Hermitian Pauli word on the other qubits. Anticommutation with $Q_3$ forces the X/Y factors, and the Pauli multiplication relation forces the same exterior word.

For the selected readout, write
\begin{equation}\label{dress:eq:am}
\begin{aligned}
 M&=a_z Z_t+(a_x X_t+a_y Y_t)\otimes W,\\
 P&=n_xX_t+n_yY_t+n_zZ_t,\qquad |a|=|n|=1.
\end{aligned}
\end{equation}
On a product eigenstate of $W$ with eigenvalue $r=\pm1$, the effective Bloch vector of $M$ is
\begin{equation}
 m_r=(r a_x,r a_y,a_z).
\end{equation}
Its overlap with $P$ is
\begin{equation}\label{dress:eq:interval}
\begin{aligned}
 c_r&=n\cdot m_r=g+r h,\\
 g&=a_zn_z,\qquad h=a_xn_x+a_yn_y,\\
 I_c&=[\min(c_-,c_+),\max(c_-,c_+)]\\
    &=[g-|h|,g+|h|].
\end{aligned}
\end{equation}
Directly, $(PM+MP)/2=g\I+hW$, so $I_c$ is its spectral interval. The ordering matters when $h<0$.

If $I_c$ is one-sided, choose its endpoint $c_r$ closest to zero. Then $|c_r|\le|g|\le1/3$. Put the other qubits in a product eigenstate of $W$ with eigenvalue $r$ and choose the target Bloch vector
\begin{equation}\label{dress:eq:optimizer}
 q=\frac{n-c_r m_r}{\sqrt{1-c_r^2}}.
\end{equation}
It has unit norm, $m_r\cdot q=0$ and $n\cdot q=\sqrt{1-c_r^2}$. The denominator is positive for the selected axis. Thus Eq.~\eqref{dress:eq:means} holds.

If $0\in I_c$, choose $r\in[-1,1]$ with $g+r h=0$ and keep the target qubit in its $+1$ $P$ eigenstate. A pure product state can realize $\langle W\rangle=r$: choose all but one nonidentity factor of $W$ in a $+1$ eigenstate, and the remaining factor in a pure state with the prescribed Pauli expectation. This gives target response one and zero $M$ response. When $h=0$, straddling implies $g=0$ and any $r$ works.

Transforming back by $V_{\rm in}^\dagger$ preserves the single-qubit product structure. The construction also realizes the full optimum for this encoded pair. For a one-sided interval let $c_*$ be its endpoint closest to zero. The identity
\begin{equation}\label{dress:eq:dual}
 (P-c_*M)^2=(1+c_*^2)\I-2c_*(g\I+hW)
\end{equation}
gives $\norm{P-c_*M}=\sqrt{1-c_*^2}$: the largest squared eigenvalue occurs at the nearer endpoint. Every state with $\langle M\rangle=0$ therefore has $\langle P\rangle\le\norm{P-c_*M}$, matching the construction. If the interval straddles zero, $\norm P=1$ is the matching upper bound. For an unselected endpoint $|c_*|=1$, a pure Bloch vector perpendicular to $m_r$ gives target response zero; that endpoint is never needed under Eq.~\eqref{dress:eq:third}.

\subsection{The joint experiment}
Select one defective site in each strip beginning at $4v\ell$. As in Section~\ref{sec:cut}, their backward patches are disjoint, including the ring seam. Tensor the single-qubit product preparations with pure spectators and transform back by $V_{\rm in}^\dagger$. For each selected physical Pauli readout $A_i$, the resulting state has $\langle U^\dagger A_iU\rangle=0$ and $\langle S^\dagger A_iS\rangle=b_i\ge b$.

Every nonempty product of the $A_i$ is itself a physical Pauli word. Equation~\eqref{eq:allmoments} therefore holds for $X$, $Y$ or $Z$ readouts without assuming factorization of the noise eigenvalues. It gives the exact uniform competitor law; target moments give independent signs of bias $pb_i$. Independent classical flips of mean $b/b_i$ equalize the biases. The argument of Section~\ref{sec:joint} now gives $D_k(pb)\ge2[1-e^{-kp^2b^2/8}]$. Since $b^2/8=1/9$, this proves Theorem~\ref{dress:thm:main}. The floor estimate $k\ge N/(8v)$ under $N\ge8v$ proves Eq.~\eqref{dress:eq:linear}. No output-state factorization is asserted.

\subsection{Sharpness of the local constant}\label{dress:sec:sharp}
The factor $2\sqrt2/3$ cannot be replaced by one solely from a defective onsite algebra and the three physical Pauli readouts. On adjacent sites $j$ and $t=j+1$, take
\begin{equation}\label{dress:eq:sharp_circuit}
 C={\rm SWAP}_{j,t}\,{\rm CNOT}_{t\to j},
\end{equation}
with the rightmost gate applied first. Then
\begin{equation}
 C^\dagger(X_j,Y_j,Z_j)C=(X_tX_j,Y_tX_j,Z_t).
\end{equation}
This is an actual depth-two nearest-neighbor circuit; extend it by identities on a sufficiently large ring.

Choose the proper rotation $A$ with columns
\begin{equation}\label{dress:eq:sharpA}
 \frac{(1,-1,0)^{\mathsf T}}{\sqrt2},\quad
 \frac{(1,1,-2)^{\mathsf T}}{\sqrt6},\quad
 \frac{(1,1,1)^{\mathsf T}}{\sqrt3},
\end{equation}
and put $B=A R_z(\pi/2)$ in the row convention of Eq.~\eqref{dress:eq:rotations}. These matrices lift to actual single-qubit unitaries, independently at output site $j$ and input site $t$. For every $i$, one has $g_i=1/3$ and $h_i=0$. Therefore
\begin{equation}\label{dress:eq:sharpanti}
 \tfrac12(P_iM_i+M_iP_i)=\I/3,\qquad
 (P_i-M_i/3)^2=8\I/9.
\end{equation}
Any density matrix with zero $M_i$ expectation has $P_i$ expectation at most $\norm{P_i-M_i/3}=\sqrt{8/9}$. The product construction attains that value for all three choices of physical axis. This proves local sharpness of the mechanism, not optimality of the packed global bound or the impossibility of finding a better site elsewhere in this circuit.

\begin{figure*}[t]
\centering\includegraphics[width=\textwidth]{figure3_dressed_bounds.pdf}
\caption{The locally dressed Clifford improvement. (a) The arbitrary-unitary guaranteed response $\sqrt{2\delta_v-\delta_v^2}$ decreases with spread, while the dressed endpoint family retains the constant single-qubit product response $2\sqrt2/3$. (b) Exact classical $D_k$ bounds at $N=2^{20}$ and $p=0.2$. Both curves apply within the restricted family; only the decreasing-response curve applies to all local unitaries. These are binomial evaluations, not million-qubit simulations or matching channel upper bounds.}\label{fig:dressed}
\end{figure*}

\section{Coherent Hamiltonian evolution}\label{sec:hamiltonian}
A time statement requires a locality comparison, rather than a putative minimum duration of each nonidentity gate. Let
\begin{equation}\label{eq:Hbudget}
 \begin{gathered}
 H(t)=\sum_Zh_Z(t),\qquad h_Z(t)=h_Z(t)^\dagger,\\
 \sup_{i,t}\sum_{Z\ni i}\norm{h_Z(t)}\le J_H,
 \end{gathered}
\end{equation}
where the interaction diameter is at most a fixed $R$ and the terms are bounded and piecewise continuous. The evolution acts on the same full qubit ring. There is no dissipation during this coherent evolution; an arbitrary Pauli channel is applied only afterward.

Osborne's boundary decomposition~\cite{Osborne2006Dynamics}, with the relative-propagator and localization machinery of Haah et al.~\cite[Lemmas 4--5 and Appendix C.4]{Haah2023Simulation}, gives a precise finite comparison. There is a constant $C_R\ge1$ depending only on the interaction range such that, for $0<\eta<1$, put
\begin{equation}\label{eq:blockscale}
 B=\left\lceil C_R\left[1+J_HT+
 \log\frac{N(1+J_HT)}\eta\right]\right\rceil.
\end{equation}
If $8B\le N$, a two-layer circuit $V$ on the original cells satisfies
\begin{equation}\label{eq:Vbound}
 \norm{U_H(T)-V}\le\eta,\qquad v=10B.
\end{equation}
Here $v$ is an integer spread budget for $V$, not its minimal spread. Appendix~\ref{app:hamiltonian} constructs blocks of length at most $8B$ and disjoint buffers of length $2B$, so their layer diameters sum to at most $10B$. These are analytic block unitaries, not gates assigned constant synthesis time. The large-block alternative is treated separately.

\Needspace{15\baselineskip}
\begin{corollary}[Coherent action]\label{cor:action}
For $\Psi_H=\Lambda\circ\Ad_{U_H(T)}$ under Eq.~\eqref{eq:Hbudget}, let $0<\eta<1$ and let $V$ approximate $U_H(T)$ within $\eta$ with integer spread budget $v\ge1$. In particular, Eq.~\eqref{eq:Vbound} supplies such a $V$ when $8B\le N$. Then
\begin{equation}\label{eq:actionfinite}
 \norm{\Psi_H-\Phi_{N,p}}_\diamond
 \ge D_{\lfloor N/(4v)\rfloor}(p b_v)-2\eta.
\end{equation}
At fixed $p>0$, fixed range and global error bounded by a fixed $\varepsilon_0<2$, one necessarily has $J_HT=\Omega(\sqrt N)$. If $J_HT=o(\sqrt N)$, the distance tends to two.
\end{corollary}
\begin{proof}
For unitary channels, $\norm{\Ad_U-\Ad_V}_\diamond\le2\norm{U-V}$, and CPTP postcomposition contracts diamond norm. The triangle inequality and Theorem~\ref{thm:main} give Eq.~\eqref{eq:actionfinite}.

For the distance limit choose $\eta=N^{-1}$. If $J_HT=o(\sqrt N)$, Eqs.~\eqref{eq:blockscale}--\eqref{eq:Vbound} give $v=o(\sqrt N)$, and the small-block condition holds eventually. For a fixed-error lower bound, choose a positive constant $\eta$ with $\varepsilon_0+2\eta<2$. The finite theorem forces $v\ge c\sqrt N$ or the stronger $v>N/8$ alternative. The additive logarithm in Eq.~\eqref{eq:blockscale} cannot supply that scale when $J_HT=o(\sqrt N)$. More quantitatively, either the action is already at least a fixed multiple of $\sqrt N$, or its logarithmic term is $O(\log N)$ and rearranging the bound forces such a multiple. If the required block scale is comparable to $N$, the same comparison of action and logarithms gives the stronger large-action alternative.
\end{proof}

This uses established unitary locality machinery, not a new simulation algorithm. It does not give an unrestricted Lindblad action bound, and it requires no time-derivative bound on the drive. Derivative assumptions used for elementary-gate synthesis are separate~\cite[footnote 3]{Haah2023Simulation}.

\section{Scope and open questions}\label{sec:scope}
The proof does not extend unchanged to Pauli errors interleaved with non-Clifford gates: conjugating an intermediate Pauli error through a later gate need not leave a Pauli operator. An endpoint non-Pauli channel can also send a zero response to a nonzero one; amplitude damping adds a constant to the Heisenberg $Z$ observable. A random mixture of distinct coherent circuits need not share one null input. These failures delimit the mechanism, rather than prove the impossibility of a different theorem in larger models. Shared endpoint Pauli randomness can correlate initially independent readouts: the equal mixture of $\I$ and $X^{\otimes N}$ acting on $\ket{0}^{\otimes N}$ is an elementary example. Majumder et al.\ study related representational separations with an \emph{intermediate} stochastic Pauli layer~\cite[Definition 1]{Majumder2026Randomness}; that model is not assumed to reduce to our endpoint model. Equation~\eqref{eq:allmoments} is therefore needed to establish the joint law for our particular witness.

The finite-circle approximate-QCA results of Ref.~\cite{Ranard2026Approximate} deserve a separate comparison. Definitions 2.1--2.2 and Eq.\ (2.3) require unital star-homomorphisms and control every unit-norm element of a local matrix algebra in operator norm. Theorem 3.1 gives finite-circle rounding, and Theorems 3.2--3.3 give interval rounding and a robust index; after coarse-graining, a ``site'' can be a many-qubit block. Our noisy channels are not homomorphisms, and the scalar overlap $\tau(PM)$ is a different metric. For example, if $P=\operatorname{diag}(\I_m,-\I_m)$ and $M$ reverses one positive and one negative entry, both are balanced, $\tau(PM)=1-4/(2m)$, yet $\norm{P-M}=2$. Thus a normalized trace estimate alone cannot be exchanged for local operator-norm control. Conversely, a block observable extracted from an index argument may contain high-weight Paulis, attenuated by $p^w$ under target depolarization. An improvement via that theory would need to account for target attenuation and recover a physical joint witness; this comparison does not rule out such an argument.

The remaining quantitative question is whether arbitrary local unitaries in the endpoint model require linear depth, as locally dressed Clifford endpoints do, or whether sublinear implementations exist. The exact spectral values in Eq.~\eqref{eq:spectral} provide possible diagnostics, but no universal spectral condition or matching square-root construction is established. Efficient witness preparation is another independent question: the proof may diagonalize a matrix of dimension $2^{2v+1}$ on each patch. Broader driven-dissipative, autonomous-embedding and leakage questions are outside this theorem. The literature comparison identifies relevant mechanisms and resource distinctions; it is not an exhaustive priority claim for the finite noisy-channel bound.

\section{Relation to the recovered driven-noise lineage}\label{sec:lineage}
The original research question allows arbitrary bounded finite-range time-dependent GKLS terms on fixed full physical cells, with no persistent auxiliary track. That class is broader than Eq.~\eqref{eq:comparator}. The recovered Original--DRE9 source archive and its separate Lean evidence clarify five distinct claims~\cite{C114HistoricalLineage}.

DRE2--4 give authored proof drafts of a finite local witness and its spatial amplification for individually GKLS local summands, with a per-site diamond-norm strength budget. Their target permits arbitrary onsite CPTP filters. At fixed action the claimed global distance tends to two; the quantitative necessary action law is only $\Omega(\log\log N)$. The argument uses a finite relative-boundary/rank mechanism and conservative conditioning and locality estimates. This article does not reprove that driven-GKLS theorem or certify its analytic joins. Its claims should not be inferred merely from the recovered archive's integrity or historical Lean acceptance.

DRE5 gives a linear-action obstruction for closed affine single-site Pauli dynamics at product-input single-Pauli expectation error below $p/\sqrt3$, with a reduced threshold under sufficiently small integrated leakage. This is a path restriction, not a property of an arbitrary final channel. DRE6 treats separated coherent pulses with Clifford endpoints and positive-rate Pauli-jump noise; its transport-rigidity and linear-action conclusion assumes unhalved diamond error $\varepsilon<p$. It also supplies a separate low-order global-error certificate. Pauli errors can be moved to an endpoint through a fixed Clifford schedule; this does not justify the same reduction through general non-Clifford dynamics or simultaneous non-Pauli dissipation.

DRE7--9 then study the endpoint class used here. DRE7's Clifford line is linear; DRE8's mixed-patch arbitrary-unitary witness gives a cube-root depth law; DRE9's pure-patch witness gives the square-root law of Theorem~\ref{thm:main}. The present locally dressed result extends the linear endpoint family and strengthens preparation to a product across individual qubits. It neither closes the arbitrary-unitary endpoint gap nor upgrades the historical general-GKLS law. The recovered native stages are preserved with their original scope, assessments and scientific-parent relations.

The available archive contains all eleven native stages, including the separate DRE4 critic. All 138 outer manifest entries and native ZIP CRCs were freshly verified, and the local copy equals its recorded cumulative hash. The earlier absent raw Lean evidence was also recovered. These are now available-source facts. They are not a claim that every external input ever consulted was recovered: DRE1's referenced source-context and pooled-literature inputs are absent from the extant native stage and the staged scientific pins. No surviving result here depends on silently filling those gaps.

\section{Verification and contributions}\label{sec:verification}
A supplied accepted Lean~4 development covers the finite cut, physical response deficit, seam-aware packing and mixed-state discrimination theorem for an actual ring gate circuit followed by arbitrary correlated endpoint Pauli noise. Its common bias is $p\delta_v$, not $pb_v$. The 92 historical proof sources, actual compiler logs and recorded artifact bindings were recovered and freshly hash-checked, not recompiled in this revision. All 323 parsed axiom outputs are standard-only, and all 454 scientific-input pins match. Appendix~\ref{app:verification} distinguishes this readback from a new compilation.

\begingroup
\setlength{\fboxsep}{5pt}
\noindent\colorbox{yellow!25}{\parbox{\dimexpr\columnwidth-2\fboxsep\relax}{\small\textbf{Earlier scoped Lean checks.} The earlier four modules with 15 named theorems check a real-coordinate optimum in one specified Jordan block, scalar square-root bias inequalities, and constant/exponent arithmetic conditional on a packing inequality. The general balanced-operator decomposition and spectral optimization, complex/mixed-state upper bound, actual pure patch construction and same-$U$ ring join remain analytic. Integer floor packing is proved arithmetically in the dressed module; its geometric physical join, inversion, asymptotics and the Hamiltonian comparison remain analytic. The additional dressed-Clifford module checks 21 abstract-label, real-coordinate and packing lemmas. None certifies the full pure-state physical theorem or the dressed-Clifford physical theorem.}}\par
\endgroup

The four earlier supplement modules were compiled and axiom-audited: every final build exited successfully, each audit used only standard axioms, and an intentionally false bias statement was rejected. Appendix~\ref{app:verification} states the precise hypotheses and reproducible evidence route. The dressed module was separately compiled and audited with 21 standard-only outputs and a rejected false unit-bias control. Separately, the inherited numerical suite was replayed with all 1,785 assertions passing and scientific outputs unchanged. The dressed diagnostics include literal four-, eight- and twelve-qubit circuits, non-Clifford raw gates, correlated/singular/negative-eigenvalue noise and independent local Pauli-embedding checks; their precise finite scopes are retained in the evidence map. Finite diagnostics support the algebra and implementation checks, not universal proofs. The figures evaluate stated classical probability formulas.

\paragraph{Lean coverage update.} Subsequent local Lean checks verify Theorem~\ref{thm:main} and Corollary~\ref{cor:depth} for pure patch-product preparation and the resulting square-root depth bound. A separate package checks Theorem~\ref{dress:thm:main} and Section~\ref{dress:sec:sharp}: the single-qubit product experiment, its linear depth bound for locally dressed Clifford endpoints, and the two-qubit local sharpness example. The sharpness statement concerns the local bound at zero target expectation. These checks were performed locally. No hosted verification is claimed for this coverage update.

Mark Gladden conceived and directs the AbPh research program at EQP AI, including prototype orchestration, research controls and supervision. OpenAI models provided substantive assistance with mathematical exploration, derivations, proof drafts, code, literature comparison, criticism, formalization and writing. AI-assisted reviews are not external human refereeing; no external human peer review is claimed.

\paragraph{Availability.} The private-review research archive is self-contained for the stated evidence: editable manuscript, figure code/data, historical proof sources and supplied reports, four earlier Lean modules, the dressed module and their accepted compilation/axiom logs, analytic source notes, and numerical diagnostics. The recovered historical source and raw-log records are separately identified; imported originals remain unchanged. Its manifest binds files by SHA-256. The included reproduction guide pins Lean and Mathlib, gives build commands, and identifies the recovered historical raw logs and their verified bindings. Comparison papers are indexed by original links and inspected versions; accompanying private-review copies carry no assumed public redistribution permission. Halmos's original full text was unavailable; Simon's primary treatment was inspected. A stable public archive identifier has not yet been assigned, for the separate research evidence.

\appendix
\section{Finite cuts and periodic packing}\label{app:cut}
Here we expand the finite points used in Lemma~\ref{lem:cut}. No thermodynamic limit, target inverse or infinite-chain index is required.

Let $\mathcal C\subset M_a\otimes M_b$ be a unital star-subalgebra containing $M_a\otimes\I$. For $X=\sum_{ij}e_{ij}\otimes X_{ij}\in\mathcal C$, matrix-unit multiplication gives $e_{ki}\,X\,e_{jl}=e_{kl}\otimes X_{ij}\in\mathcal C$. Summing the terms $k=l$ gives $\I\otimes X_{ij}\in\mathcal C$. Define $\mathcal B=\{B:\I\otimes B\in\mathcal C\}$. Then every coefficient of $X$ is in $\mathcal B$, and conversely $(e_{ij}\otimes\I)(\I\otimes B)\in\mathcal C$. Hence $\mathcal C=M_a\otimes\mathcal B$.

Apply this to Eq.~\eqref{eq:inclusions}. If the left half contains $n_-$ cells, $\dim_\C F(\algebra_-)=4^{n_-}$ and $\dim_\C\algebra_{\rm deep}=4^{n_--v}$. Thus the boundary factor has dimension $4^v$. Normalized partial trace onto $W$ removes the deep factor and leaves its image in $\mathcal B$. It is an orthogonal projection in normalized Hilbert--Schmidt space, so $K$ is contractive. For any finite-rank contraction $B$, $|\Tr B|\le\norm B_1\le\rank B$; this proves Eq.~\eqref{eq:ranktrace} without a positivity assumption on $T_s^\dagger K$.

For the sign convention, fix the onsite $X,Z$ signs in $T_s$ before defining $\mathcal E^\dagger=T_s^\dagger K$. The adjoint of a matrix-algebra embedding for normalized trace is normalized partial trace followed by inverse identification. Thus $\mathcal E^\dagger$ is completely positive and unital, as required for a reduced channel. With $d=2^m$ and $|\Omega\rangle=d^{-1/2}\sum_a|a,a\rangle$, a Pauli basis orthonormal for normalized trace gives
\begin{equation}\label{eq:choiexpand}
\begin{aligned}
 \langle\Omega|J(\mathcal E)|\Omega\rangle
 &=\frac1{4^m}\Tr_{\rm HS}(\mathcal E)\\
 &=\frac1{4^m}\Tr_{\rm HS}(T_s^\dagger K).
\end{aligned}
\end{equation}
Hermiticity preservation makes the matrix of $\mathcal E$ real in a Hermitian orthonormal operator basis. Hence its superoperator trace is real and equals that of its Hilbert--Schmidt adjoint. For any Hermitian $B$,
\[
 \Tr[J(\mathcal E)(B\otimes B^{\mathrm T})]
 =\tau(B\mathcal E^\dagger(B)).
\]
For onsite $X,Z$ this is $|g_{j,\alpha}|$. No further signs belong in the Bell tests: the signs are already absorbed into $T_s$. The ordinary projectors $Q_B=(\I+B\otimes B^{\mathrm T})/2$ have product $|\Omega\rangle\langle\Omega|$. The operator inequality $\I-\prod_BQ_B\le\sum_B(\I-Q_B)$ gives Eq.~\eqref{eq:bell}. This derives the reduced-channel version directly instead of assuming an extension of a two-unitary compiling result.

For a periodic lift, choose representatives of the supports of each gate as short intervals in the integer cover of the ring and repeat them with period $N$. Copies of each disjoint layer remain disjoint. Keep a finite interval containing the entire causal region of the chosen output strip, with an additional boundary margin, and discard only gates outside or crossing its distant ends. Conjugating an output observable layer by layer is unchanged on this region. The forward spread is bounded by $\sum r_\ell\le v$, and the inverse schedule has the same bound. A strip of $v+1$ output sites has a causal window of at most $3v+1\le N$ sites, so no distinct copies of a ring cell are identified there. Products with its shifted input Pauli are supported in that same window. Normalized trace over spectator cells is one, so the ring and lifted-open overlaps coincide. The open-chain cut may be placed at the right endpoint of any such strip.

For the packing, write $j_i=4vi+s_i$, $0\le s_i\le v$. Adjacent selected centers satisfy $j_{i+1}-j_i\ge3v$. The cyclic closing gap is at least
\begin{equation}\label{eq:seam}
 N+j_0-j_{k-1}\ge N-4v(k-1)-v\ge3v.
\end{equation}
Intervals of integer sites $[j_i-v,j_i+v]$ therefore do not intersect, even for $v=1$ and across the seam. If $k=1$, there is just one proper patch. Each target source $j_i+1$ lies inside its patch, and its normalized trace convention agrees with that on the full ring.

\Needspace{10\baselineskip}
\section{Endpoint degeneracies}\label{app:geometry}
For completeness, let $u$ be a unit eigenvector of $EME$ on $\operatorname{ran}E$, with eigenvalue $c\in(-1,1)$, and $s=\sqrt{1-c^2}$. Since $EMu=cu$, the vector $w=(Mu-cu)/s$ lies in $\ker E$. Directly from $M^2=\I$,
\begin{equation}\label{eq:uw}
 Mu=cu+sw,\quad Mw=su-cw,\quad
 Pu=u,\quad Pw=-w.
\end{equation}
Orthogonal eigenvectors of $EME$ give orthogonal pairs, since $\langle Mu_i,Mu_j\rangle=\langle u_i,u_j\rangle$. These blocks each have zero $P$ and $M$ trace.

On the remaining simultaneous eigenspaces of $P$ and $M$, write the four dimensions as $n_{++}$, $n_{+-}$, $n_{-+}$ and $n_{--}$. Trace balance gives
\begin{equation}\label{eq:multiplicity}
\begin{aligned}
 n_{++}+n_{+-}&=n_{-+}+n_{--},\\
 n_{++}+n_{-+}&=n_{+-}+n_{--}.
\end{aligned}
\end{equation}
Consequently $n_{++}=n_{--}$ and $n_{+-}=n_{-+}$. Pairing these spaces produces the $c=1$ and $c=-1$ blocks. Thus the eigenvalues of $EME|_{\operatorname{ran}E}$ are precisely the block parameters, each occurring twice in $C$. Their arithmetic mean is $\tau(PM)$.

If $c_-<0<c_+$, choose normalized eigenvectors $u_-,u_+$ for these extreme compression eigenvalues. The vector
\begin{equation}\label{eq:straddle}
 \psi=\sqrt{\frac{c_+}{c_+-c_-}}u_-
 +\sqrt{\frac{-c_-}{c_+-c_-}}u_+
\end{equation}
lies in $P=1$, has norm one and has $\langle M\rangle=0$. If an endpoint is zero, its eigenvector suffices. This handles the interval-straddling case, including degenerate compression spectra.

For a strictly one-sided interval with $|c_*|<1$, the cross term of Eq.~\eqref{eq:state} is $-\sgn(c_*)|c_*|s=-c_*s$, cancelling the diagonal $M$ expectation $c_*s$. If $|c_*|=1$, the whole interval is that endpoint and $M=\pm P$; balance supplies both $P$ eigenspaces. Together with Eq.~\eqref{eq:dual}, these cases prove pure attainment and the mixed upper bound in every finite dimension allowed by the lemma.

The unbalanced counterexample in the main text is also immediate without numerical optimization. Writing diagonal probabilities as $r_1,\ldots,r_4$, zero $M$ expectation forces $r_4=1/2$. Hence $\Tr(P\rho)=2r_1-1\le0$, with equality attainable. Off-diagonal entries cannot change either objective or constraint because both matrices are diagonal.

\section{Bounded-drive block comparison}\label{app:hamiltonian}
We record the analytic construction behind Eq.~\eqref{eq:Vbound}. The argument is one-dimensional boundary patching. Osborne explicitly allows time-dependent interactions~\cite[p.\ 2]{Osborne2006Dynamics}. Haah et al.\ provide the propagator identities and localization machinery~\cite[Lemmas 4--5, Appendix C.4]{Haah2023Simulation}. Their printed localization formulas use time-independent notation; the bounded-drive extension below uses time-ordered integrals and uniform norm bounds. No ancillary register or gate-synthesis estimate is used.

Fix $0<\eta<1$ and $B$ as in Eq.~\eqref{eq:blockscale}, with $C_R$ large enough that $B\ge R$ and the estimate below holds. Suppose $8B\le N$. Take $q=\lfloor N/(4B)\rfloor\ge2$ blocks whose integer lengths differ by at most one. Every block has between $4B$ and $8B$ cells. Delete terms crossing block boundaries to obtain $H_0(t)$ and write $H_\partial=H-H_0$. The corresponding $U_0(t)$ is a product of block unitaries. The right relative propagator
\begin{equation}\label{eq:relative}
 W(t)=U_0(t)^\dagger U_H(t)
\end{equation}
satisfies
\begin{equation}\label{eq:ordering}
 i\dot W(t)=K(t)W(t),\qquad
 K(t)=U_0(t)^\dagger H_\partial(t)U_0(t).
\end{equation}
This order is important: $U_H=U_0W$, not $WU_0$ in general.

Group the boundary terms by cut $c$. Their total initial norm at any cut is $O_R(J_H)$, by the local budget in Eq.~\eqref{eq:Hbudget}. Coarse-grain a fixed number of cells depending on $R$ and rescale time by $J_H$ (the case $J_H=0$ is trivial). The per-site budget in Eq.~\eqref{eq:Hbudget} then gives uniformly bounded finite-range interactions, so the time-ordered Lieb--Robinson expansion has constants depending only on $R$. A source-centered localization bound gives a Hermitian approximation $K_c^{(B)}(t)$ on the $B$ cells to each side of cut $c$, with
\begin{equation}\label{eq:LR}
 \norm{K_c(t)-K_c^{(B)}(t)}
 \le a_RJ_H\exp(a'_RJ_HT-\mu_R B)
\end{equation}
for $0\le t\le T$. One can obtain it by evolving the same boundary observable under the restriction of $H_0$ to that neighborhood. The time-ordered expansion bounds each interaction by its uniform norm, so the estimate is uniform for bounded piecewise-continuous drives; no time derivative or commutativity assumption is needed.

The buffers for different cuts are disjoint, so $K^{(B)}=\sum_cK_c^{(B)}$ generates a product $W^{(B)}$ of disjoint buffer unitaries. Unitary Duhamel stability gives
\begin{equation}\label{eq:globalpatch}
\begin{aligned}
 \norm{U_H(T)-U_0(T)W^{(B)}(T)}
 &\le\int_0^T\norm{K(t)-K^{(B)}(t)}\,dt\\
 &\le a_RNJ_HTe^{a'_RJ_HT-\mu_R B}.
\end{aligned}
\end{equation}
Using $N$ instead of the number of cuts is a conservative bound. There is no additional inverse-evolution amplification because the propagators are unitary. The same conclusion follows interval by interval across the finitely many continuity pieces, or by bounded-drive approximation if the piecewise-continuous convention permits locally finite partitions.

Choosing $C_R$ sufficiently large in Eq.~\eqref{eq:blockscale} makes Eq.~\eqref{eq:globalpatch} at most $\eta$: the linear $J_HT$ term dominates the light-cone exponent, and the logarithm absorbs $N J_HT/\eta$. The block factor $U_0(T)$ has gate diameter at most $8B-1$, and the buffer factor $W^{(B)}(T)$ has gate diameter at most $2B-1$. In chronological order the buffer gates act first and the block gates second, consistent with $V=U_0(T)W^{(B)}(T)$. The two layer diameters sum to at most $10B$, proving Eq.~\eqref{eq:Vbound} with the integer budget $v=10B$. The small-block condition $8B\le N$ is only for constructing $V$; it need not imply $N\ge4v$, and the finite discrimination bound may be zero.

If $8B>N$, do not invoke the partition. For fixed $\eta$ or $\eta=N^{-1}$, an action $J_HT=o(\sqrt N)$ gives $B=o(\sqrt N)$, so this large-block case is eventually impossible. More generally, if the action is below any fixed multiple of $\sqrt N$, the logarithmic contribution is $O(\log N)$; failure of $8B\le N$ would force the stronger linear action scale. This supplies the alternative used in Corollary~\ref{cor:action}.

\Needspace{8\baselineskip}
\section{Formal and numerical evidence}\label{app:verification}
The accepted proof source distinguishes the actual gate schedule from a generic causal automorphism. In namespace \texttt{C114.Circuit}, the following declarations are the principal anchors:
\begingroup
\raggedright
\begin{itemize}
\item \texttt{actual\_\allowbreak ring\_\allowbreak strip\_\allowbreak exists\_\allowbreak local\_\allowbreak deficit} proves Lemma~\ref{lem:cut}'s finite response statement from the actual ring gate-range budget.
\item \texttt{actualRingImplementation\_\allowbreak operator} identifies each implementation Kraus operator as $\sqrt{q_w}P_wU$ for that same whole circuit.
\item \texttt{actualRingTarget\_\allowbreak heis\_\allowbreak tensor} identifies the shifted independently depolarizing target in original ring coordinates, independently of the selected grouping.
\item \texttt{actual\_\allowbreak ring\_\allowbreak global\_\allowbreak source\_\allowbreak constant} gives the actual-ring mixed-input output-distance, diamond-distance, binomial, affinity and exponential chain with common bias $3p/[4(v+1)]$.
\item \texttt{actual\_\allowbreak ring\_\allowbreak correlated\_\allowbreak pauli\_\allowbreak diamond\_\allowbreak exponential} gives the mixed-input exponential lower bound with probabilities on literal full-ring Pauli words.
\end{itemize}
\endgroup
The supporting claims map supplies exact filenames, locations and report hashes. These declarations do not contain the pure optimization, its connection to the full-ring witness, the square-root asymptotics or the Hamiltonian argument. The fresh supplement described next does not import this physical chain or verify those downstream statements.

The original compact manuscript package omitted the raw \texttt{checks/} tree. The intact local case now supplies it. Fresh readback verifies all 92 canonical source hashes, 92 compiler-log hashes, retained compiled-object bindings, 323 parsed standard-only axiom outputs and 454 scientific-input pins. The saved run records a complete zero-reuse build on 19 October 2026. The November readback confirms those exact saved records, not a newly executed historical typecheck. All 92 recovered sources also equal the earlier compact package sources byte for byte.

The earlier four-module supplement uses Lean~4.35.0 and Mathlib commit \texttt{56a005855ea17e0b0958f73ec801ae140b0a1679}. It contains exactly four modules and 15 named theorems:
\begingroup\raggedright
\begin{itemize}
\item \texttt{C114PureBlockCoordinates} (2): an explicit real unit vector and matching real-coordinate upper bound in one already specified block $P=Z$, $M=cZ+\sqrt{1-c^2}X$, including $c=0,\pm1$.
\item \texttt{C114PureBiasBridge} (5): scalar bias comparisons. Its \texttt{physical\_bias\_bridge} assumes the physical attainment inequality $\sqrt{1-g^2}\le b$; it does not construct a patch state.
\item \texttt{C114DepthConstant} (5): exact scalar $39/64$ arithmetic and an exponent bound conditional on $N\le8kv$ and $39\le64vb^2$.
\item \texttt{C114ScopedPureBridge} (3): combines the real-block optimum and scalar results. Its \texttt{pure\_exponent\_from\_packing} still assumes $N\le8kv$, with real variables; integer floor packing is not proved.
\end{itemize}
\endgroup
All four final builds exited zero. Each of the 15 explicit axiom audits reports only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; source audits found no proof holes or new axioms. A negative control asserting unit pure bias at $g=1$ was correctly rejected. Source hashes, final logs, timings, the negative control and a pinned portable project are included under \texttt{evidence/} in the source package.

The remaining analytic scope is the general balanced-operator decomposition, endpoint pairing, spectral-interval optimization, complex/mixed-state upper certificate, physical pure-patch attainment and the same-$U$ ring join through joint moments and diamond discrimination. The later dressed module proves the natural-number floor inequality, but not the physical geometric join. Finite-size inversions, asymptotics and the Hamiltonian consequence remain analytic. The real-coordinate optimum does not replace the operator proof in Section~\ref{sec:pure}.

The numerical replay is independent of that compilation status: the unchanged diagnostic program passed 1,785 assertions; its witness and scientific results were unchanged, with only Python-version metadata differing. The package also includes the independent AI critic's finite diagnostic code and results. Such checks can catch errors but cannot prove universal statements or establish priority.

The figure program verifies $D_k(b)$ against direct summation for small $k$ and uses a stable binomial-tail formula at large $k$. If $0<b<1$, the likelihood ratio exceeds one when
\begin{equation}\label{eq:threshold}
 t>t_*:=\frac{-k\log(1-b)}{\log(1+b)-\log(1-b)}.
\end{equation}
For $m=\lfloor t_*\rfloor+1$, the exact distance is
\begin{equation}\label{eq:binomialtails}
\begin{aligned}
 D_k(b)=2\Bigl[&\Pr\!\left(\mathrm{Bin}\left(k,\frac{1+b}{2}\right)\ge m\right)\\
 &-\Pr\!\left(\mathrm{Bin}(k,\tfrac12)\ge m\right)\Bigr].
\end{aligned}
\end{equation}
At an integer threshold, inclusion of the equality event changes nothing because its two masses agree. Endpoint values are handled separately. Plot data are numerical evaluations of these formulas, not measured transport data.

\section{Dressed endpoint formal scope}\label{app:dressed}
The additional module \texttt{C114DressedClifford} has 21 audited lemmas. It proves the abstract additive-subgroup at-most-one implication, the three-axis overlap budget and $1/3$ selection, scalar bias bounds, a unit Bloch vector perpendicular to a given vector, a zero-affine-expectation purification step, a realizable straddling mean, the explicit Bloch optimizer, endpoint-versus-midpoint arithmetic, and $N\le8v\lfloor N/(4v)\rfloor$ under $v\ge1$, $N\ge8v$. It does not prove that an actual Clifford embedding satisfies the abstract label assumptions, the physical $SU(2)$/$SO(3)$ dictionary, boundary-algebra factorization, ordered periodic lift, tensor-product purification induction, correlated joint law or diamond-distance join. The physical dual certificate is analytic.

The accepted build uses Lean~4.35.0, commit \texttt{eb6cafb7290e}, and the same pinned Mathlib as the four-module supplement. All 21 audits use only standard axioms; the false unit-bias control is rejected. Existing restored dependencies were used, not a clean-machine public restoration. The accepted runner uses one Lean thread and a 4096 MB managed-memory ceiling; an earlier 2048 MB failure is preserved separately. Reproduction instructions identify accepted and failed logs explicitly.

Author checks recorded 18,700 assertions plus nine shifted-sharpness checks, including repeated scalar and packing cases. Independent small-label enumeration tested 8,496 defective signed two- and three-qubit embeddings at sampled rotations; this does not exhaust continuous rotations. A separate manuscript audit checked 288 ring schedules and open lifts, 57,741 packing configurations and 30 literal four-, eight- and twelve-qubit executions, including 120 non-Clifford two-qubit raw gates. A later independent audit added 1,204 local dual/product cases, 400 product purifications and 20 generic non-Clifford finite-open circuits. These finite diagnostics and earlier manuscript verdicts attach to their recorded snapshots, not automatically to this combined revision.

The exact figure data, source hashes, review scope and current-revision disposition are in the accompanying evidence map. Integrity verification checks bytes; numerical tests check finite cases; Lean proves its stated formal propositions; analytic mathematical arguments carry the remaining physical claims. None is described as universal experimental validation or external human refereeing.

\balance
\bibliographystyle{unsrtnat}
\bibliography{references}

\begin{thebibliography}{18}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Gross et~al.(2012)Gross, Nesme, Vogts, and Werner]{Gross2012Index}
D.~Gross, V.~Nesme, H.~Vogts, and R.~F. Werner.
\newblock Index theory of one dimensional quantum walks and cellular automata.
\newblock \emph{Communications in Mathematical Physics}, 310:\penalty0
  419--454, 2012.
\newblock \doi{10.1007/s00220-012-1423-1}.
\newblock URL \url{https://arxiv.org/abs/0910.3675v2}.

\bibitem[Ranard et~al.(2022)Ranard, Walter, and Witteveen]{Ranard2022Converse}
Daniel Ranard, Michael Walter, and Freek Witteveen.
\newblock A converse to {Lieb--Robinson} bounds in one dimension using index
  theory.
\newblock \emph{Annales Henri Poincar{\'e}}, 23:\penalty0 3905--3979, 2022.
\newblock \doi{10.1007/s00023-022-01193-x}.
\newblock URL \url{https://arxiv.org/abs/2012.00741v2}.

\bibitem[Ranard et~al.(2026)Ranard, Walter, and
  Witteveen]{Ranard2026Approximate}
Daniel Ranard, Michael Walter, and Freek Witteveen.
\newblock Approximate {QCAs} in one dimension using approximate algebras, 2026.
\newblock URL \url{https://arxiv.org/abs/2603.08702v1}.
\newblock Version 1, 9 March 2026.

\bibitem[Khatri et~al.(2019)Khatri, LaRose, Poremba, Cincio, Sornborger, and
  Coles]{Khatri2019Compiling}
Sumeet Khatri, Ryan LaRose, Alexander Poremba, Lukasz Cincio, Andrew~T.
  Sornborger, and Patrick~J. Coles.
\newblock Quantum-assisted quantum compiling.
\newblock \emph{Quantum}, 3:\penalty0 140, 2019.
\newblock \doi{10.22331/q-2019-05-13-140}.
\newblock URL \url{https://arxiv.org/abs/1807.00800v5}.

\bibitem[Halmos(1969)]{Halmos1969Subspaces}
P.~R. Halmos.
\newblock Two subspaces.
\newblock \emph{Transactions of the American Mathematical Society},
  144:\penalty0 381--389, 1969.
\newblock \doi{10.1090/S0002-9947-1969-0251519-5}.
\newblock URL \url{https://doi.org/10.1090/S0002-9947-1969-0251519-5}.

\bibitem[Simon(2017)]{Simon2017Projections}
Barry Simon.
\newblock Unitaries permuting two orthogonal projections.
\newblock \emph{Linear Algebra and its Applications}, 528:\penalty0 436--441,
  2017.
\newblock URL \url{https://arxiv.org/abs/1703.05437v2}.

\bibitem[Kastoryano et~al.(2012)Kastoryano, Reeb, and
  Wolf]{Kastoryano2012Cutoff}
Michael~J. Kastoryano, David Reeb, and Michael~M. Wolf.
\newblock A cutoff phenomenon for quantum {Markov} chains.
\newblock \emph{Journal of Physics A: Mathematical and Theoretical},
  45\penalty0 (7):\penalty0 075307, 2012.
\newblock \doi{10.1088/1751-8113/45/7/075307}.
\newblock URL \url{https://arxiv.org/abs/1111.2123v2}.

\bibitem[Wagner et~al.(2024)Wagner, Nigmatullin, Gilchrist, and
  Brennen]{Wagner2024Information}
Elisabeth Wagner, Ramil Nigmatullin, Alexei Gilchrist, and Gavin~K. Brennen.
\newblock Information flow in non-unitary quantum cellular automata.
\newblock \emph{SciPost Physics}, 16:\penalty0 014, 2024.
\newblock \doi{10.21468/SciPostPhys.16.1.014}.
\newblock URL \url{https://scipost.org/SciPostPhys.16.1.014}.

\bibitem[Stucchi et~al.(2026)Stucchi, Cirac, Trivedi, and
  Styliaris]{Stucchi2026Channels}
Giorgio Stucchi, J.~Ignacio Cirac, Rahul Trivedi, and Georgios Styliaris.
\newblock Structure and classification of matrix product quantum channels.
\newblock \emph{Physical Review Letters}, 137:\penalty0 120401, 2026.
\newblock \doi{10.1103/4216-bgrp}.
\newblock URL \url{https://arxiv.org/abs/2603.19866v2}.

\bibitem[Shen et~al.(2026)Shen, Wu, Yuan, and Zhang]{Shen2026Shallow}
Zheyu Shen, Yusen Wu, Xiao Yuan, and Yukun Zhang.
\newblock Shallow quantum circuits for geometrically local {Lindblad} dynamics,
  2026.
\newblock URL \url{https://arxiv.org/abs/2610.05362v1}.
\newblock Version 1, 4 October 2026.

\bibitem[Bouland et~al.(2018)Bouland, Fitzsimons, and
  Koh]{Bouland2018Conjugated}
Adam Bouland, Joseph~F. Fitzsimons, and Dax~Enshan Koh.
\newblock Complexity classification of conjugated clifford circuits.
\newblock In \emph{33rd Computational Complexity Conference}, volume 102 of
  \emph{LIPIcs}, pages 21:1--21:25, 2018.
\newblock \doi{10.4230/LIPIcs.CCC.2018.21}.
\newblock URL \url{https://arxiv.org/abs/1709.01805v2}.

\bibitem[Nelson et~al.(2026)Nelson, Rajakumar, Hangleiter, and
  Gullans]{Nelson2026Noisy}
J.~Nelson, J.~Rajakumar, D.~Hangleiter, and M.~J. Gullans.
\newblock Polynomial-time classical simulation of noisy quantum circuits with
  naturally fault-tolerant gates, 2026.
\newblock URL \url{https://arxiv.org/abs/2411.02535v3}.
\newblock Inspected version 3.

\bibitem[Zhang et~al.(2026)Zhang, Vijay, Gu, and Bao]{Zhang2026Designs}
Y.~Zhang, S.~Vijay, Y.~Gu, and Y.~Bao.
\newblock Designs from magic-augmented clifford circuits.
\newblock \emph{PRX Quantum}, 7:\penalty0 010344, 2026.
\newblock \doi{10.1103/myrb-nyhf}.
\newblock URL \url{https://arxiv.org/abs/2507.02828v2}.

\bibitem[Pahari(2026)]{Pahari2026Masking}
B.~R. Pahari.
\newblock Classification and exact local masking in finite-field clifford
  dual-unitary circuits, 2026.
\newblock URL \url{https://arxiv.org/abs/2607.00210v2}.
\newblock Version 2, Section 10, Theorem 10.2.

\bibitem[Osborne(2006)]{Osborne2006Dynamics}
Tobias~J. Osborne.
\newblock The dynamics of {1D} quantum spin systems can be approximated
  efficiently.
\newblock \emph{Physical Review Letters}, 97:\penalty0 157202, 2006.
\newblock \doi{10.1103/PhysRevLett.97.157202}.
\newblock URL \url{https://arxiv.org/abs/quant-ph/0508031v2}.

\bibitem[Haah et~al.(2023)Haah, Hastings, Kothari, and Low]{Haah2023Simulation}
Jeongwan Haah, Matthew~B. Hastings, Robin Kothari, and Guang~Hao Low.
\newblock Quantum algorithm for simulating real time evolution of lattice
  {Hamiltonians}.
\newblock \emph{SIAM Journal on Computing}, 52\penalty0 (6):\penalty0
  FOCS18--250--FOCS18--284, 2023.
\newblock \doi{10.1137/18M1231511}.
\newblock URL \url{https://arxiv.org/abs/1801.03922v4}.
\newblock First published online 12 January 2021.

\bibitem[Majumder et~al.(2026)Majumder, Krumm, Nautrup, and
  Briegel]{Majumder2026Randomness}
Arunava Majumder, Marius Krumm, Hendrik~Poulsen Nautrup, and Hans~J. Briegel.
\newblock Representational separation between unitary and channel quantum
  generative models via shared classical randomness at shallow depth, 2026.
\newblock URL \url{https://arxiv.org/abs/2608.05110v1}.
\newblock Version 1, 5 August 2026.

\bibitem[Gladden(2026)]{C114HistoricalLineage}
Mark Gladden.
\newblock {C114 / CXS61-12q} original--dre9 cumulative research archive, 2026.
\newblock Private research source, recovered and integrity-checked 9 November
  2026. Eleven native stages, including the separate DRE4 critic. No public
  archive identifier. Exact stage and file bindings are in the accompanying
  provenance record.

\end{thebibliography}

\par\smallskip\noindent\textit{Manuscript license.} \href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}. Copyright \textcopyright\ 2026 Mark Gladden.
\end{document}